\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\supp}{supp}

\allowdisplaybreaks[1]
\title[Robust tomography from incomplete bases]{Robust low-rank tomography from incomplete random bases and unequal block measurements}
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\subjclass[2020]{Primary 94A12, 15A83; Secondary 81P50, 11G05}
\keywords{Incomplete measurements, weighted least absolute deviations, Quantum tomography, phase retrieval, random basis, spectral flow, canonical height}
\date{}
\hypersetup{pdftitle={Robust low-rank tomography from incomplete random bases and unequal block measurements},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
For uniform recovery of rank-$k$ states in dimension $n$, order $nk$ retained outcomes suffice across independent Haar settings with arbitrary orthogonal blocks of rank at most $n/2$, even with a constant fraction of arbitrary corruptions. Weighted least absolute deviations achieve this order. The same event gives an oracle inequality for every density matrix, with nuclear tail divided by $\sqrt{k}$. We apply the real version to conjugate branches of a moving central zero. A bounded number of markings then controls all real point directions in the height metric.
\end{abstract}
\maketitle

\section{Whole bases and merged outcomes}

Let $n\ge3$ and work over $\R$ or $\C$. Fix a partition of $\{1,\ldots,n\}$ into $b$ blocks of cardinality one or two, with coordinate projections $P_j$. For $m$ independent Haar bases $U_i$ define
\[
 (\mathcal A X)_{ij}=\tr(U_iP_j U_i^* X),
 \qquad L(X)=m^{-1}\|\mathcal A X\|_1 .
\]
The domain is the real vector space of self-adjoint matrices. A state is positive semidefinite of trace one. For a state $X$ let $\tau_k(X)$ denote the sum of the eigenvalues beyond the largest $k$.

\begin{theorem}\label{main}
There are absolute constants $c,C,\alpha>0$ with the following property. Let $1\le k\le n$ and $m\ge Ck$. With probability at least $1-2\exp(-cmn)$, simultaneously for all states $X$, all arrays $e$ and all arrays $z$ supported on at most $\alpha mb$ entries, every solution of
\[
 \min_{Y\ge0,\ \tr Y=1}\|\mathcal A Y-y\|_1,\qquad
 y=\mathcal A X+e+z ,
\]
satisfies
\[
 \|\widehat X-X\|_F\le C\left(\frac{\|e\|_1}{m}
                            +\frac{\tau_k(X)}{\sqrt{k}}\right).
\]
The locations, signs and sizes of the corruptions may depend on the bases and on $X$.
\end{theorem}

The programme uses neither the rank nor a noise bound. For $\tau_k=0$ and $e=0$ one recovers the state without error. The order in independent settings cannot be reduced. Already real rank-$k$ states have dimension $nk-k(k-1)/2-1$ by the full-column factorisation modulo the orthogonal group. Each setting supplies at most $b-1$ free coordinates. Invariance of domain applied in a chart requires $m(b-1)$ at least that dimension for continuous injective measurement.

Voroninski \cite{V} treats recovery of pure states from a constant number of random bases. Kueng, Rauhut and Terstiege \cite{K} prove uniform recovery from independent rank-one measurements. Robust PhaseLift with arbitrary outliers for independent Gaussian observations was developed by Hand \cite{H}. The assertion here combines general rank, complete settings, a possible loss of all within-pair contrasts, and uniform sparse corruption. The proof works at the level of a whole orthogonal decomposition.

\section{A trimmed lower bound}

Use $\|X\|_*$ for the sum of singular values and set
\[
 X^\circ=X-\frac{\tr X}{n}I,\quad
 F(X)=L(X^\circ),\quad
 G(X)=\max_{|S|\le\alpha mb}\frac{\|(\mathcal A X^\circ)_S\|_1}{m}.
\]
Both $F$ and $G$ are seminorms. Centering is important for approximating traceless matrices by spectral truncations, which may have large traces.

\begin{lemma}\label{mom}
With universal $a>0$ and $B<\infty$,
\[
 a\|X^\circ\|_F\le \E F(X)\le B\|X^\circ\|_F,\qquad
 \E G(X)\le B\sqrt{\alpha}\|X^\circ\|_F .
\]
\end{lemma}
\begin{proof}
Assume $H=X^\circ$ has unit Frobenius norm. For a Haar unit vector $u$, $Z=u^* H u$ has second moment $2/[n(n+2)]$ over $\R$ and $1/[n(n+1)]$ over $\C$. Its fourth moment is at most $C_0/n^4$. Indeed write a standard Gaussian as $g=Ru$ with independent radius, with $\E|g_j|^2=1$. In an eigenbasis $g^*Hg=\sum_l\lambda_l(|g_l|^2-1)$. The variance is $2$ or $1$, and the fourth moment is bounded by a constant times $(\sum_l\lambda_l^2)^2$ by independence and centering. Divide by $\E R^4=n(n+2)$ or $n(n+1)$ for the second moment, and by $\E R^8\ge n^4$ for the fourth.

The $n$ column values sum to zero, so two distinct ones have covariance $-\E Z^2/(n-1)$. For a block of size $h$ the second moment of the sum $W$ is $h(n-h)\E Z^2/(n-1)$. It is comparable to $n^{-2}$ in both allowed sizes, and $\E W^4\le 16\E Z^4$. Interpolation gives $\E |W|\ge(\E W^2)^{3/2}/(\E W^4)^{1/2}\ge c_0/n$. Summing proves both estimates for $F$. For $G$ bound every selected sum by $\sqrt{\alpha mb}\|\mathcal A H\|_2/m$ and use the second moment.
\end{proof}

\begin{lemma}\label{unif}
For each fixed $D\ge1$ one may choose $C_D,c_D>0$ and absolute $\alpha,a_1>0$ such that, for $m\ge C_D k$, with probability at least $1-2e^{-c_Dmn}$,
\begin{equation}\label{cone}
 F(H)-2G(H)\ge a_1\|H\|_F
 \quad\text{if }\tr H=0,\quad \|H\|_*\le D\sqrt k\|H\|_F .
\end{equation}
\end{lemma}

\begin{proof}
For $\|X\|_F\le1$, $F(X)$ and $G(X)$ are $2/\sqrt m$-Lipschitz in the product Hilbert--Schmidt metric. Within one basis the sum of absolute differences is bounded by
\[
 \sup_{\substack{T=\sum_j t_j P_j\\ |t_j|\le1}}
 \big|\tr X^\circ(UTU^*-VT V^*)\big|\le 2\|U-V\|_F .
\]
The maximum over subsets satisfies the same estimate. In the real case changing the sign of one column has no effect, so we may sample from $SO(n)$. Haar concentration on products \cite[Theorem~5.17]{M} bounds the probability of deviation by $t$ from the mean by $2e^{-c mn t^2}$ for either function.

Fix a small absolute $\eta>0$. For $s\le n$ the unit Frobenius ball of rank at most $s$ admits an $\varepsilon$-net of cardinality $(C/\varepsilon)^{Cns}$ in that ball. Write $X=V\diag(\lambda)V^*$ with $V$ an $s$-frame and $\|\lambda\|_2\le1$. Use an operator-norm net of frames and a Euclidean net of eigenvalues, both at radius $\varepsilon/3$. Volume comparison in each ambient norm ball gives the count, and telescoping the product gives the distance.

Take deviation $\eta/4$ on this net for both functions. For fixed sufficiently small $\varepsilon$ depending only on $\eta,B$, the event has probability at least $1-2e^{-c_\eta mn}$ if $m\ge C_\eta s$. Write $M_s$ for the supremum of $F$ on the ball in question. A difference from a net point is a sum of two rank-at-most-$s$ matrices with sum of Frobenius norms at most $\sqrt2\varepsilon$ by spectral splitting. Thus
$M_s\le B+\eta/4+\sqrt2\varepsilon M_s$.
For $\eta\le1$ this gives $M_s\le2(B+1)$ if $\varepsilon$ is small. Since $G\le F$, approximation now yields for all ranks at most $s$
\[
 F(X)\ge a\|X^\circ\|_F-\eta\|X\|_F,\qquad
 G(X)\le(B\sqrt\alpha+\eta)\|X\|_F .
\]
For the first estimate use $\|(X-Y)^\circ\|_F\le\|X-Y\|_F$.

Choose $s=\min(n,\lceil L_0 D^2 k\rceil)$ with $L_0$ an absolute constant. Split an $H$ as in \eqref{cone} of unit Frobenius norm into spectral blocks $H_0,H_1,\ldots$ of size $s$ in decreasing order of absolute eigenvalue. If $s<n$, then
\[
 \sum_{l\ge1}\|H_l\|_F\le \|H\|_*/\sqrt s\le L_0^{-1/2}
\]
by bounding each entry by the preceding block average. For $s=n$ the sum is zero. In particular $\|H_0^\circ\|_F\ge1-L_0^{-1/2}$. The reverse triangle inequality for $F$ and the triangle inequality for $G$ give
\[
 F(H)-2G(H)\ge a-3\eta-2B\sqrt\alpha
             -\big(a+6(B+1)\big)L_0^{-1/2}.
\]
Choose $\eta,\alpha$ small and $L_0$ large to leave $a/2$. All choices are independent of $n,k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $H=\widehat X-X$ and $P$ be a leading rank-$k$ spectral projector of $X$. Put $Q=I-P$. We have $\tr H=0$ and
\[
 \|QHQ\|_*\le\tr Q(\widehat X+X)Q=2\tau_k(X)-\tr PHP .
\]
Also $H-QHQ$ has rank at most $2k$ and Frobenius norm at most $\|H\|_F$. Thus $\|H\|_*\le(1+\sqrt2)\sqrt k\|H\|_F+2\tau_k(X)$. Unless $\|H\|_F\le2\tau_k(X)/\sqrt{k}$ the cone condition holds with $D=4$. Optimality and the triangle inequality on and off $S=\supp z$ imply
\[
 m(F(H)-2G(H))\le
 \|(\mathcal A H)_{S^c}\|_1-\|(\mathcal A H)_S\|_1
 \le 2\|e\|_1 .
\]
Apply Lemma~\ref{unif}.
\end{proof}

\begin{corollary}\label{result:4}
In each basis draw $N$ independent categorical samples with the stated block probabilities and report the empirical frequencies. Allow an arbitrary additional change to at most $\alpha mb$ reported entries. Conditional on the good bases in Theorem~\ref{main}, the expected Frobenius error is at most $C(\sqrt{b/N}+\tau_k(X)/\sqrt k)$.
\end{corollary}
\begin{proof}
The expected squared Euclidean frequency error in each basis is at most $1/N$. Apply Cauchy--Schwarz and the deterministic estimate.
\end{proof}

\section{Arbitrary ranks, incomplete bases and the number of outcomes}

A laboratory may mix binary tests with many-outcome settings, or record only selected outcomes of each setting. The relevant budget for uniform recovery is the total number of retained projectors. The following version permits unrelated ranks within a single setting.

For each $i$ choose any nonempty orthogonal family of projections $P_{ij}$ with ranks $1\le h_{ij}\le n/2$. Rotate the family by an independent Haar matrix $U_i$. Write $B$ for the total number of projections, $R_{ij}=U_iP_{ij}U_i^*$ and
\[
 w_{ij}=n/\sqrt{h_{ij}},\qquad (\mathcal B X)_{ij}=w_{ij}\tr R_{ij} X .
\]
The families and omissions are fixed before the rotations. In any complete decomposition with at least two blocks one can discard the largest block and keep all remaining outcomes.

\begin{theorem}\label{arbitrary}
If $B\ge Cnk$, then with probability at least $1-2e^{-cB}$ the following holds simultaneously for every state $X$, every perturbation $e$ and every $z$ supported on at most $\alpha B$ cells. Given raw reports $y_{ij}=\tr(R_{ij}X)+e_{ij}+z_{ij}$, a state $Y$ minimizing $\|\mathcal B Y-wy\|_1$ satisfies
\[
 \|Y-X\|_F\le C\left(\frac{\sum w_{ij}|e_{ij}|}{B}
                          +\frac{\tau_k(X)}{\sqrt k}\right).
\]
Products of arrays here are entrywise. An objective error $\epsilon$ adds $C\epsilon/B$ to the bound. For complete settings of sizes $b_i\ge2$, the condition $\sum_i(b_i-1)\ge Cnk$ is thus sufficient and optimal up to constants, uniformly over block ranks.
\end{theorem}

Lipschitz concentration with a global bound on the derivative can lose a factor $n$ for an incomplete rank-one setting. Instead we estimate the exponential moment of the squared derivative. This retains the contribution of even a single small block.

\begin{lemma}\label{haar}
For traceless $H$ of Frobenius norm one, put $T=\|\mathcal B H\|_1$ or $T=\max_{|S|\le\alpha B}\|(\mathcal B H)_S\|_1$. For absolute constants, both choices satisfy
\[
 \log \E\exp(t(T-\E T))\le C B t^2\quad (|t|\le c).
\]
The first expectation $\E T$ lies in $[cB,CB]$ and the second is at most $C\sqrt\alpha B$.
\end{lemma}
\begin{proof}
For a rank $h$ block the second moment in Lemma~\ref{mom} is comparable to $h/n^2$. Its fourth moment is $O(h^2/n^4)$. Indeed, condition on the unordered column values and compare a sum of $h$ entries without replacement with independent sampling from these values. The latter dominates for the fourth power by Hoeffding's convex comparison \cite{Hoe}. To see this directly, take the multiplicity pattern of the independent sample, pad it to $h$ places with zeros, and permute it randomly over a uniform $h$-subset. The conditional expectation given the subset is its sum. For the independent sample the conditional fourth moment is $h m_4+3h(h-1)m_2^2$, with $m_j$ the empirical moments and $m_1=0$. Use $m_2^2\le m_4$ and Lemma~\ref{mom}. Interpolation and Cauchy--Schwarz now give the expectations.

Each $T$ is a maximum of linear combinations with multipliers bounded by one. Differentiating along the unitary or orthogonal group and using orthogonality of the blocks gives almost everywhere
\[
 \|\nabla T\|^2\le 4nD,\qquad
 D=n\sum_{ij}\frac{\tr H^2 R_{ij}}{h_{ij}}.
\]
Indeed the contribution for setting $i$ is bounded by four times the squared Frobenius norm of $H U_i\sum_j a_{ij}w_{ij}P_{ij}$ for suitable $|a_{ij}|\le1$. For some absolute $a>0$,
$\log\E e^{aD}\le CB$. Diagonalize $H^2$ and use convexity to reduce to a single unit vector. In one setting the random quantity is then $n\sum_l d_l |u_l|^2$ for a uniform unit vector $u$, with $0\le d_l\le1$ and sum equal to the number of retained blocks. Replacing $n$ by an independent squared Gaussian radius increases the exponential moment by Jensen's inequality. The Gaussian product has log moment at most $C\sum_l d_l$ by the scalar square transform. Multiply across settings.

Write $A(t)=\log\E e^{tT}$, $J=tA'-A$ and $\E_t$ for tilted expectation. The logarithmic Sobolev inequality on the product groups with constant $C/n$ \cite[Chapter~5]{M} gives
\[
 J\le Ct^2\E_t D\le Ct^2(J+CB)/a .
\]
The second step follows by Jensen applied to $e^{aD}$ divided by the tilt density. In the real case use special orthogonal matrices, since a reflection in a common eigenvector commutes with every projector of the setting. Absorb $J$ for small $|t|$ and integrate $(A/t)'=J/t^2$ on either side of zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{arbitrary}]
For the two seminorms of Lemma~\ref{unif} replace $\mathcal A/m$ by $\mathcal B/B$. The lemma just proved gives for each unit ball point a deviation of at most $\eta/4$ except on a set of probability $4e^{-c_\eta B}$, by homogeneity and Chernoff's bound. The net of size $(C/\varepsilon)^{Cns}$ therefore works for $B\ge C_\eta ns$. The deterministic spectral splitting and cone arguments in Lemma~\ref{unif} and Theorem~\ref{main} apply unchanged. An objective error increases the right side of the comparison of residuals by $\epsilon$. The necessity for complete settings follows from the dimension bound above.
\end{proof}

For the iteration below $\|\mathcal B\|_{F\to2}^2\le mn^2$ by orthogonality of the normalized projectors. If a complete setting has $b$ equal ranks and $N$ independent shots, the expected normalized weighted error is at most $\sqrt{n/N}$ by Cauchy--Schwarz. Thus equal ranks ranging from one to $n/2$ share the same per-setting statistical error scale, although the required number of settings changes.

\section{A stopping rule with statistical meaning}

The error estimate admits an observable correction term for an unfinished optimisation. For a trial state $Y$ and real array $p$ with $\|p\|_\infty\le1$, put
\[
 g(Y,p)=\|\mathcal A Y-y\|_1+\langle p,y\rangle
                -\lambda_{\min}(\mathcal A^*p),\quad
 \mathcal A^*p=\sum_{ij}p_{ij}U_iP_jU_i^* .
\]
This is nonnegative since minimising a linear functional over states returns the least eigenvalue. More precisely the optimum of the programme is at least $\lambda_{\min}(\mathcal A^*p)-\langle p,y\rangle$. Thus
\[
 \|Y-X\|_F\le C\left(
      \frac{\|e\|_1+g(Y,p)}{m}+\frac{\tau_k(X)}{\sqrt k}\right)
\]
on the same event. Indeed the comparison of $Y$ with $X$ in the proof of Theorem~\ref{main} costs at most $g(Y,p)$ in the objective. For frequency observations one can therefore stop at gap $m\sqrt{b/N}$ without changing the order of the expected error.

To implement the test, the orthogonality of the block projectors within one basis gives $\|\mathcal A\|_{F\to2}^2\le2m$. The primal-dual iteration of Chambolle and Pock \cite{CP} with $\sigma\tau<1/(2m)$ is
\[
 p^+=\operatorname{clip}_{[-1,1]}(p+\sigma(\mathcal A\bar Y-y)),\qquad
 Y^+=\Pi(Y-\tau\mathcal A^*p^+),\qquad \bar Y^+=2Y^+-Y ,
\]
where $\Pi$ projects onto states. Start with $\bar Y=Y=I/n$ and $p=0$. The projection keeps an eigenbasis and projects the eigenvalues onto the probability simplex. This follows by writing the squared distance in that basis, where dropping off-diagonal entries preserves feasibility and decreases distance. The gap estimate is valid at any step.

\section{Moving zeros and point directions}

Let $J/\Q$ be a non-CM elliptic curve of rank $n\ge3$. On $J(\Q)\otimes\R$ take the height metric $S(P,P)=2\widehat h(P)$. In the construction of OpenAI \cite[Theorems~1.1 and 12.3]{OXVIII}, a small real skew operator with algebraically independent upper entries over a specified countable field gives a marked splitting at the centre. A real two-plane of rotation gives conjugate branches. Each receives half the squared norm of the projection onto the plane. In odd dimension the stationary line contributes its full squared projection. These data require the marked classes, since the zero trajectories only record velocities.

\begin{corollary}\label{result:5}
There exist $m=O(k)$ such markings for which all weighted ensembles of at most $k$ unit point directions, with nonnegative weights summing to one, have their second moment recovered with the error bound of Theorem~\ref{main} from the summed conjugate shares and the stationary share when present. For one direction this gives uniform recovery modulo sign from $O(1)$ markings.
\end{corollary}
\begin{proof}
Choose independent skew matrices with upper entries independent standard real Gaussians, conditioning each on a sufficiently small operator norm. The law is conjugation invariant. Except on a null set the rotation speeds are simple up to sign, and the upper entries avoid every algebraic relation over the countable field in the construction of \cite{OXVIII} preceding its simultaneous change of norm characters. Ordering by speed gives the Haar law of the orthogonal decomposition by uniqueness of invariant probability on the orbit. Each marking may be constructed separately. Thus some tuple is admissible and satisfies Theorem~\ref{main}. The measured array is $\mathcal A X$ for $X=\sum_l w_l x_l x_l^{\mathsf T}$. For two unit vectors $x,y$,
$\|xx^{\mathsf T}-yy^{\mathsf T}\|_F^2=2(1-|\langle x,y\rangle|^2)$, which controls the squared distance modulo sign.
\end{proof}

For instance in rank four a setting gives one plane probability and its complement. In rank two the only paired block is the entire space, and every unit vector gives the same data. The moment lower bound in Lemma~\ref{mom} identifies exactly this loss.

\end{document}